\documentclass[11pt,a4paper]{article}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage[a4paper,margin=24mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,tabularx}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage[colorlinks=true,linkcolor=primary,citecolor=primary,urlcolor=primary]{hyperref}

\definecolor{primary}{RGB}{24,78,119}
\definecolor{accent}{RGB}{168,50,50}
\definecolor{tealcol}{RGB}{20,115,105}
\definecolor{slate}{RGB}{70,82,96}

\hypersetup{
  pdftitle={A Vorticity Form of the Second Basic Estimate for the Plane Steady Navier-Stokes Equations},
  pdfauthor={Mingyang Wu},
  pdfsubject={35Q30, 76D05, 35Q31, 35B45}
}

\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\w}{\mathbf{w}}
\newcommand{\uvec}{\mathbf{u}}
\newcommand{\vvec}{\mathbf{v}}
\newcommand{\hvec}{\mathbf{h}}
\newcommand{\mean}[1]{\overline{#1}}
\newcommand{\Om}{\Omega}
\DeclareMathOperator{\dv}{div}

\DeclareMathOperator{\osc}{osc}
\DeclareMathOperator{\supp}{supp}

\title{\textbf{A Vorticity Form of the Second Basic Estimate for the\\
Plane Steady Navier--Stokes Equations}}

\author{Mingyang Wu\thanks{Shandong University of Science and Technology. Email: \texttt{mingyangwu2024@163.com}.}}
\date{}

\begin{document}

\maketitle

\begin{abstract}
For plane steady Navier--Stokes flows in expanding annuli whose boundary velocities tend uniformly to constant vectors $\w_0$ and $\w_\infty$, we prove the estimate $|\w_0 - \w_\infty| \le C D_{\omega,*}/m$, where $D_{\omega,*}$ is the limit of the vorticity energies and $m = \max\{|\w_0|, |\w_\infty|\} > 0$. Thus the Dirichlet integral in the second basic estimate may be replaced completely by the vorticity energy, answering Open Question~(Q2) of Korobkov and Zhuang. The new ingredient concerns the two-dimensional steady Euler flows arising in the two boundary layers. If a weak $H^1_{\mathrm{loc}}(\overline{\Om})$ steady Euler velocity $\vvec$ equals a constant vector $\w$ on the unit circle $S_1$ and has finite Dirichlet integral $E = \int_\Om |\nabla\vvec|^2\,dz$, then $\big||\vvec|^2 - |\w|^2\big| \le C_1 E$ almost everywhere, both inside the unit disk and in its exterior; consequently $\vvec \equiv \w$ whenever $\w \neq \mathbf{0}$ and $E \le \varepsilon |\w|^2$ for a universal constant $\varepsilon > 0$. The uniform speed-square bound comes from a Hardy-space pressure estimate via a weak Neumann problem and conformal reflection, combined with a level-line analysis of the stream function and a Faber--Krahn bound on closed streamlines.
\end{abstract}



\tableofcontents

\section{Introduction and Main Results}

We consider the two-dimensional stationary incompressible Navier--Stokes equations
\begin{equation}\label{eq:NS}
  -\Delta \w + (\w \cdot \nabla)\w + \nabla p = 0, \qquad \dv \w = 0
\end{equation}
in planar annuli $\Om_{r_{1k}, r_{2k}} := \{z \in \R^2 : r_{1k} < |z| < r_{2k}\}$. Write $B := \{z \in \R^2 : |z| < 1\}$, $B_r := \{|z| < r\}$, $S_r := \{|z| = r\}$, and let $\mean{f}(r) := \frac{1}{2\pi r}\int_{S_r} f\,ds$ denote the circle mean of $f$ on $S_r$. Adopting the vorticity sign convention $\omega := \partial_y w_1 - \partial_x w_2$, we define the Dirichlet integral and the vorticity energy (enstrophy) on $\Om_{r_{1k},r_{2k}}$ by
\[
  D(\w) := \int_{\Om_{r_{1k},r_{2k}}} |\nabla \w|^2\,dz, \qquad
  D_\omega(\w) := \int_{\Om_{r_{1k},r_{2k}}} \omega^2\,dz.
\]
Assume that $r_{1k} \to \infty$ and $r_{2k}/r_{1k} \to \infty$ as $k \to \infty$, that there exist constant vectors $\w_0, \w_\infty \in \R^2$ such that
\begin{equation}\label{eq:hyp}
  \begin{aligned}
    \max_{S_{r_{1k}}} |\w_k - \w_0| &\to 0, &
    \max_{S_{r_{2k}}} |\w_k - \w_\infty| &\to 0,\\
    D(\w_k) &\to D_* < \infty, &
    D_\omega(\w_k) &\to E,
  \end{aligned}
\end{equation}
and that $m := \max\{|\w_0|, |\w_\infty|\} > 0$.

The \emph{second basic estimate} of Guillod--Korobkov--Ren~\cite{GKR23} (see also \cite[Proposition~14]{KR23}) asserts that there is a universal constant $C_0 > 0$ such that $|\w_0 - \w_\infty| \le C_0 D_*/m$. In~\cite[Section~6, (Q2)]{KZ26}, Korobkov and Zhuang asked whether there exists a version of this estimate in which $D_*$ is partly or wholly replaced by the vorticity energy $E$. Our first main result answers this question affirmatively in full.

\begin{theorem}\label{thm:main-NS}
There exists a universal constant $C > 0$ such that, under the hypotheses~\eqref{eq:hyp},
\begin{equation}\label{eq:main-NS}
  |\w_0 - \w_\infty| \le C \frac{E}{m}.
\end{equation}
In particular, $E = 0$ forces $\w_0 = \w_\infty$, even if $D_* > 0$.
\end{theorem}

The proof of Theorem~\ref{thm:main-NS} relies on a new quantitative estimate and small-energy rigidity theorem for weak steady Euler solutions with constant boundary velocity on the unit circle, valid both inside the unit disk and in its exterior.

\begin{theorem}\label{thm:main-Euler}
Let $\Om$ be either the unit disk $B$ or its exterior $\R^2 \setminus \overline{B}$, and let $\vvec \in H^1_{\mathrm{loc}}(\overline{\Om}; \R^2)$ be a weak solution of the steady Euler system
\begin{equation}\label{eq:Euler}
  (\vvec \cdot \nabla)\vvec + \nabla q = 0, \qquad \dv \vvec = 0 \qquad \text{in } \Om,
\end{equation}
with constant trace $\vvec = \w$ on $S_1$ and finite Dirichlet integral $E := \int_\Om |\nabla\vvec|^2\,dz < \infty$. Then there exists a universal constant $C_1 > 0$ such that
\begin{equation}\label{eq:speed-bound}
  \bigl|\,|\vvec|^2 - |\w|^2\,\bigr| \le C_1 E \qquad \text{a.e.\ in } \Om.
\end{equation}
Moreover, there exists a universal constant $\varepsilon > 0$ such that if $\w \neq \mathbf{0}$ and $E \le \varepsilon |\w|^2$, then $\vvec \equiv \w$ in $\Om$.
\end{theorem}

No smallness assumption on $E$ is required for~\eqref{eq:speed-bound}. We do not know whether the linear dependence $E/m$ in Theorem~\ref{thm:main-NS} is optimal.

\begin{remark}\label{rem:zhang}
A Liouville theorem for the steady Euler system in the unit disk with constant boundary velocity under an explicit energy bound ($E < 8\pi|\w|^2$) appears in the recent preprint of G.~Zhang~\cite{Zha26}, which also observes via a Bessel-function example that some energy bound is necessary. The rigidity statement for the disk in Theorem~\ref{thm:main-Euler} should therefore not be regarded as new without a comparison with that work. By contrast, the global speed-square bound~\eqref{eq:speed-bound} without smallness and the exterior-domain rigidity in Theorem~\ref{thm:main-Euler} are obtained here by a different method tailored to both boundary layers of Theorem~\ref{thm:main-NS}.
\end{remark}

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[scale=0.92, every node/.style={font=\footnotesize}]
  \fill[primary!8] (0,0) circle (3.25);
  \fill[tealcol!10] (0,0) circle (2.40);
  \fill[accent!10] (0,0) circle (1.42);
  \fill[white] (0,0) circle (0.76);

  \draw[thick, accent] (0,0) circle (0.76);
  \draw[dashed, thick, slate] (0,0) circle (1.42);
  \draw[dashed, thick, slate] (0,0) circle (2.40);
  \draw[thick, primary] (0,0) circle (3.25);

  \node[accent] at (0, 0) {$S_{r_{1k}}$};
  \node[slate] at (42:1.66) {$S_{\rho_{1k}}$};
  \node[slate] at (42:2.66) {$S_{\rho_{2k}}$};
  \node[primary] at (42:3.56) {$S_{r_{2k}}$};

  \node[accent] at (-90:1.09) {\scriptsize Inner BL};
  \node[tealcol, align=center] at (-90:1.91) {\scriptsize Middle annulus\\[-2pt]\scriptsize $\limsup D \le E$};
  \node[primary] at (-90:2.82) {\scriptsize Outer BL};

  \node[draw=accent, fill=accent!6, rounded corners=3pt, text width=6.1cm, align=left, inner sep=5.5pt] (box1) at (7.55, 2.25) {%
    \textbf{\color{accent}Inner blow-up} $\uvec_k(Z)=\w_k(r_{1k}Z)$\\[1pt]
    Euler limit $\uvec$ on $\R^2\setminus\overline{B}$, $\uvec|_{S_1}=\w_0$,\\
    $D(\uvec)=D_\omega(\uvec)\le E$; Thm.~\ref{thm:main-Euler} $\Rightarrow \uvec\equiv\w_0$.
  };
  \node[draw=tealcol, fill=tealcol!6, rounded corners=3pt, text width=6.1cm, align=left, inner sep=5.5pt] (box2) at (7.55, 0.0) {%
    \textbf{\color{tealcol}Middle zone} $\Om_{\rho_{1k},\rho_{2k}}$\\[1pt]
    Lemma~\ref{lem:defect}: $\limsup D \le E$;\\
    Second basic est.~\cite{GKR23}: $|\w'_0-\w'_\infty|\le C_0 E/m$.
  };
  \node[draw=primary, fill=primary!6, rounded corners=3pt, text width=6.1cm, align=left, inner sep=5.5pt] (box3) at (7.55, -2.25) {%
    \textbf{\color{primary}Outer blow-down} $\vvec_k(Z)=\w_k(r_{2k}Z)$\\[1pt]
    Euler limit $\vvec$ on $B$ ($0$ removable), $\vvec|_{S_1}=\w_\infty$,\\
    $D(\vvec)=D_\omega(\vvec)\le E$; Thm.~\ref{thm:main-Euler} $\Rightarrow \vvec\equiv\w_\infty$.
  };

  \draw[-{Stealth[length=2.2mm]}, accent, thick] (14:1.10) to[out=22,in=180] (box1.west);
  \draw[-{Stealth[length=2.2mm]}, tealcol, thick] (0:1.92) -- (box2.west);
  \draw[-{Stealth[length=2.2mm]}, primary, thick] (-14:2.82) to[out=-22,in=180] (box3.west);
\end{tikzpicture}
\caption{Three-zone reduction in the proof of Theorem~\ref{thm:main-NS}: on good intermediate circles $S_{\rho_{1k}}, S_{\rho_{2k}}$, Lemma~\ref{lem:defect} reduces the middle Dirichlet energy to $E$, while Theorem~\ref{thm:main-Euler} locks both boundary-layer Euler limits to constant flows when $E < \eta m^2$.}
\label{fig:three-zone}
\end{figure}

\section{Hardy-Space Pressure Estimate and Reflection}

Throughout Sections~2--4, let $\Om$, $\vvec$, $\w$, and $E$ be as in Theorem~\ref{thm:main-Euler}. Set $a := |\w|$ and define $\hvec := \vvec - \w$ in $\Om$, extended by $\mathbf{0}$ outside $\Om$. Since $\vvec \in H^1_{\mathrm{loc}}(\overline{\Om})$ and $\vvec|_{S_1} = \w$, we have $\hvec \in H^1_{\mathrm{loc}}(\R^2)$, $\dv \hvec = 0$ in $\mathcal{D}'(\R^2)$, and $\int_{\R^2} |\nabla\hvec|^2\,dz = E$. Moreover, by two-dimensional Sobolev embedding, $\vvec \in L^r_{\mathrm{loc}}(\overline{\Om})$ for all $r < \infty$, so $(\vvec\cdot\nabla)\vvec \in L^p_{\mathrm{loc}}(\overline{\Om})$ for all $p < 2$, and hence the pressure $q$ in~\eqref{eq:Euler} satisfies $q \in W^{1,p}_{\mathrm{loc}}(\overline{\Om})$ for every $p < 2$.

\begin{lemma}\label{lem:pressure}
After adding a suitable constant to $q$, there exists a universal constant $A > 0$ such that
\begin{equation}\label{eq:pressure-bound}
  |q(z)| \le A E \qquad \text{for all } z \in \overline{\Om}.
\end{equation}
In the exterior case $\Om = \R^2\setminus\overline{B}$, $q(z)$ converges to a finite limit uniformly as $|z| \to \infty$.
\end{lemma}

\begin{proof}
Define $f := \sum_{i,j=1}^2 (\partial_j h_i)(\partial_i h_j)$ on $\R^2$, which vanishes outside $\Om$. For each $j \in \{1,2\}$, the vector field $\mathbf{a}^{(j)} := (\partial_j h_1, \partial_j h_2) \in L^2(\R^2;\R^2)$ satisfies $\dv \mathbf{a}^{(j)} = \partial_j(\dv\hvec) = 0$ in $\mathcal{D}'(\R^2)$, while $\mathbf{b}^{(j)} := \nabla h_j \in L^2(\R^2;\R^2)$ is curl-free. By the compensated compactness theorem of Coifman--Lions--Meyer--Semmes~\cite{CLMS93}, $f = \sum_{j=1}^2 \mathbf{a}^{(j)}\cdot \mathbf{b}^{(j)}$ belongs to the Hardy space $\mathcal{H}^1(\R^2)$ with
\[
  \|f\|_{\mathcal{H}^1(\R^2)} \le C \int_{\R^2} |\nabla\hvec|^2\,dz = C E.
\]
Consequently, the Newtonian potential $\hat{q}(z) := -\frac{1}{2\pi}\int_{\R^2} \ln|z-y|\,f(y)\,dy$ solving $-\Delta\hat{q} = f$ in $\R^2$ satisfies $D^2\hat{q} \in \mathcal{H}^1(\R^2) \subset L^1(\R^2)$ (by Calderón--Zygmund theory on $\mathcal{H}^1$) and, via $\mathcal{H}^1$--$\mathrm{BMO}$ duality and density of compactly supported zero-mean smooth functions in $\mathcal{H}^1(\R^2)$,
\[
  \hat{q} \in C_0(\R^2) \cap W^{2,1}_{\mathrm{loc}}(\R^2), \qquad
  \|\hat{q}\|_{L^\infty(\R^2)} + \|\nabla\hat{q}\|_{L^2(\R^2)} \le C E.
\]

\emph{Step~1: Weak Neumann problem.} We claim that for every $\varphi \in C_c^\infty(\R^2)$,
\begin{equation}\label{eq:weak-neumann}
  \int_\Om \nabla q \cdot \nabla\varphi\,dz = \int_\Om f \varphi\,dz.
\end{equation}
From~\eqref{eq:Euler} we have $\int_\Om \nabla q \cdot \nabla\varphi = -\int_\Om [(\w\cdot\nabla)\hvec + (\hvec\cdot\nabla)\hvec]\cdot \nabla\varphi$. For any fixed $\varphi \in C_c^\infty(\R^2)$, choose $R > 1$ with $\supp\varphi \subset B_R$. Since $\hvec$ vanishes outside $\Om$ and is divergence-free, radial dilation ($\hvec_\lambda(z) := \hvec(z/\lambda)$ for $\lambda \in (0,1)$ when $\Om = B$, and $\hvec_\lambda(z) := \hvec(\lambda z)$ for $\lambda \in (0,1)$ when $\Om = \R^2\setminus\overline{B}$) followed by standard mollification yields smooth solenoidal fields $\hvec_n \in C^\infty(\R^2;\R^2)$ vanishing in a neighborhood of $S_1$ (and outside $\Om$) such that $\hvec_n \to \hvec$ in $H^1(B_R)$. For each $\hvec_n$, integration by parts without boundary terms gives
\[
  \int_\Om (\w\cdot\nabla)\hvec_n \cdot \nabla\varphi = -\int_\Om (\w\cdot\nabla)(\dv\hvec_n)\,\varphi = 0
\]
and
\[
  -\int_\Om h_{n,i}\,\partial_i h_{n,j}\,\partial_j\varphi
  = \int_\Om \partial_j(h_{n,i}\,\partial_i h_{n,j})\,\varphi
  = \int_\Om (\partial_j h_{n,i})(\partial_i h_{n,j})\,\varphi.
\]
Passing to the limit $n\to\infty$ in $H^1(B_R) \hookrightarrow L^4(B_R)$ proves~\eqref{eq:weak-neumann}.

\emph{Step~2: Conformal reflection.} Let $z^* := z/|z|^2$ denote inversion in $S_1$, and define $\tilde{q}(z) := \hat{q}(z) + \hat{q}(z^*)$ for $z \in \Om \setminus \{0\}$. Since $f$ vanishes outside $\Om$, $\hat{q}(z^*)$ is harmonic in $\Om\setminus\{0\}$; in the disk case $\Om = B$, the boundedness of $\hat{q}$ implies that the singularity at $0$ is removable, so $\tilde{q}$ is continuous on $\overline{\Om}$ and $\nabla\tilde{q} \in L^2(\Om)$ (by conformal invariance of the Dirichlet integral). Moreover, for any $\varphi \in C_c^\infty(\R^2)$, define the reflected test function $\tilde{\varphi}(z) := \varphi(z)$ for $z\in\Om$ and $\tilde{\varphi}(z) := \varphi(z^*)$ for $z\in\R^2\setminus\overline{\Om}$. Then $\tilde{\varphi}$ is continuous across $S_1$ with $\nabla\tilde{\varphi} \in L^2(\R^2)$ (in the disk case $|\nabla(\varphi(w^*))| = O(|w|^{-2}) \in L^2(\R^2\setminus\overline{B})$; in the exterior case $\varphi(w^*) = 0$ near $w=0$). By conformal invariance of the Dirichlet inner product and $\supp f \subset \overline{\Om}$,
\[
  \int_\Om \nabla\tilde{q}\cdot\nabla\varphi\,dz
  = \int_\Om \nabla\hat{q}\cdot\nabla\varphi\,dz + \int_{\R^2\setminus\overline{\Om}} \nabla\hat{q}(w)\cdot\nabla(\varphi(w^*))\,dw
  = \int_{\R^2} \nabla\hat{q}\cdot\nabla\tilde{\varphi}\,dz
  = \int_\Om f\varphi\,dz.
\]
Hence $s := q - \tilde{q}$ is harmonic in $\Om$ and satisfies $\int_\Om \nabla s \cdot \nabla\varphi\,dz = 0$ for all $\varphi \in C_c^\infty(\R^2)$, i.e., $s$ is harmonic in $\Om$ with homogeneous Neumann data on $S_1$.

\emph{Step~3: Identification of $s$.} In the disk case $\Om = B$, the unique harmonic functions with zero Neumann data are constants, so $s$ is constant. In the exterior case $\Om = \R^2\setminus\overline{B}$, since $\hvec|_{S_1} = \mathbf{0}$, Cauchy--Schwarz in the radial variable gives
\[
  \int_0^{2\pi} |\hvec(r,\theta)|^2\,d\theta
  = \int_0^{2\pi} \left|\int_1^r \partial_\rho \hvec(\rho,\theta)\,d\rho\right|^2 d\theta
  \le (\ln r)\int_{1<|z|<r} |\nabla\hvec|^2\,dz \le E \ln r.
\]
Therefore, on $A_{R,2R} := \{R < |z| < 2R\}$ ($R \ge 2$), $\|\vvec\|_{L^2(A_{R,2R})} \le C_\vvec R\sqrt{\ln R}$, and hence
\[
  \int_{A_{R,2R}} |\nabla q|\,dz \le \int_{A_{R,2R}} |\vvec|\,|\nabla\vvec|\,dz \le C_\vvec R\sqrt{\ln R}.
\]
Since also $\nabla\tilde{q} \in L^2(\Om)$, we have $\int_{A_{R,2R}} |\nabla s|\,dz \le C_\vvec R\sqrt{\ln R}$. By the mean value property for the harmonic field $\nabla s$ on $B_{|z|/4}(z) \subset A_{|z|/2,2|z|}$ ($|z|\ge 4$),
\[
  |\nabla s(z)| \le \frac{16}{\pi |z|^2} \int_{B_{|z|/4}(z)} |\nabla s|\,dy = O\!\left(\frac{\sqrt{\ln|z|}}{|z|}\right) \to 0 \qquad (|z|\to\infty).
\]
Expanding $s$ in polar Fourier series in $\R^2\setminus\overline{B}$, the decay $|\nabla s| \to 0$ eliminates all positive powers $r^k$ ($k\ge 1$), and the Neumann condition $\partial_r s = 0$ on $S_1$ then eliminates the $\ln r$ term and all negative powers $r^{-k}$ ($k\ge 1$). Thus $s$ is constant in both cases.

Subtracting this constant leaves $q = \tilde{q} = \hat{q}(z) + \hat{q}(z^*)$, so $|q| \le 2\|\hat{q}\|_{L^\infty(\R^2)} \le AE$ with $A$ universal. In the exterior case, $\hat{q}(z) \to 0$ and $\hat{q}(z^*) \to \hat{q}(0)$ uniformly as $|z|\to\infty$, so $q(z) \to \hat{q}(0)$.
\end{proof}

From now on we normalize $q$ as in Lemma~\ref{lem:pressure}, and introduce the Bernoulli head
\begin{equation}\label{eq:Bernoulli}
  \Phi := q + \frac{1}{2}|\vvec|^2, \qquad
  \nabla\Phi = \omega\,\vvec^\perp, \qquad
  \vvec^\perp := (-v_2, v_1).
\end{equation}
Indeed, $(\vvec\cdot\nabla)\vvec = \nabla\bigl(\tfrac{1}{2}|\vvec|^2\bigr) - \omega\,\vvec^\perp$, so~\eqref{eq:Euler} immediately yields $\nabla\Phi = \omega\,\vvec^\perp$ in $\Om$.

\section{Level Lines and Proof of the Speed-Square Estimate}

Write $\vvec = \nabla^\perp\psi := (-\partial_y\psi, \partial_x\psi)$, so that $\Delta\psi = -\omega$. Extend $\vvec$ by the constant vector $\w$ outside $\Om$ and extend $q$ across $S_1$ by a bounded Sobolev extension operator; then $\psi \in W^{2,2}_{\mathrm{loc}}(\R^2)$ and $\Phi \in W^{1,p}_{\mathrm{loc}}(\R^2)$ for every $p < 2$. Note that on $S_1$ we have $\nabla\psi = (-v_2, v_1) = (-w_2, w_1)$ tangentially, so $\psi|_{S_1}$ is Lipschitz (in fact affine in $z$).

\begin{lemma}\label{lem:level-lines}
For almost every $t \in \R$: the level set $\{\psi = t\}$ is a locally finite union of disjoint $C^1$ curves on which $\nabla\psi \neq \mathbf{0}$, and the quasicontinuous representative of $\Phi$ is constant on each connected component $\Gamma$ of $\{\psi = t\} \cap \Om$, up to and including its endpoints on $S_1$, where it equals $\frac{1}{2}a^2 + q$.
\end{lemma}

\begin{proof}
The first assertion is the Morse--Sard theorem for $W^{2,1}_{\mathrm{loc}}$ functions~\cite{BKK13}. Fix $p \in (3/2, 2)$ and choose smooth functions $\Phi_j \to \Phi$ in $W^{1,p}_{\mathrm{loc}}(\R^2)$ such that $\sum_j \|\Phi_j - \Phi\|_{W^{1,p}(K)} < \infty$ on every compact set $K \subset \R^2$. Then $\Phi_j \to \Phi$ pointwise outside a set $Z$ of $p$-capacity zero, hence of Hausdorff dimension at most $2 - p < 1/2$. Since $\psi \in W^{2,2}_{\mathrm{loc}}(\R^2) \hookrightarrow C^{0,\alpha}_{\mathrm{loc}}(\R^2)$ for every $\alpha < 1$, choosing $\alpha \in (2-p, 1)$ ensures that $\psi(Z)$ has one-dimensional Lebesgue measure zero.

By the coarea formula on each compact set $K \subset \R^2$,
\[
  \int_\R \int_{K\cap\{\psi=t\}} \bigl(|\nabla\Phi_j - \nabla\Phi| + |\Phi_j - \Phi|\bigr)\,d\mathcal{H}^1\,dt
  = \int_K \bigl(|\nabla\Phi_j - \nabla\Phi| + |\Phi_j - \Phi|\bigr)\,|\vvec|\,dz,
\]
which is summable in $j$ because $|\vvec| \in L^{p'}(K)$. Consequently, for a.e.\ $t \notin \psi(Z)$, $\Phi_j \to \Phi$ in $W^{1,1}$ on every compact arc of $\{\psi = t\}$ and pointwise everywhere on $\{\psi = t\}$. Moreover, $\vvec\cdot\nabla\Phi = \omega\,\vvec\cdot\vvec^\perp = 0$ a.e.\ in $\Om$, so by the coarea formula the tangential derivative of $\Phi$ along $\{\psi = t\}\cap\Om$ vanishes $\mathcal{H}^1$-a.e.\ for a.e.\ $t$. This yields constancy of $\Phi$ on each component $\Gamma$ of $\{\psi=t\}\cap\Om$, continuously up to its endpoints on $S_1$. Finally, since $q$ is continuous up to $S_1$ and $\vvec = \w$ on $S_1$ in the trace sense, $\Phi = \frac{1}{2}a^2 + q$ on $S_1$ outside an $\mathcal{H}^1$-null set $N_1 \subset S_1$. Because $\psi|_{S_1}$ is Lipschitz, $\psi(N_1)$ has measure zero.
\end{proof}

\begin{lemma}[Closed level lines]\label{lem:closed-lines}
For almost every $t \in \R$, if a component $\Gamma \subset \Om$ of $\{\psi = t\}$ is a closed curve, then the constant value $c$ of $\Phi$ on $\Gamma$ satisfies
\begin{equation}\label{eq:closed-bound}
  c \le (A + 1)E.
\end{equation}
\end{lemma}

\begin{proof}
Let $V \subset \R^2$ be the bounded Jordan domain enclosed by $\Gamma$ (in the exterior case $V$ may contain $B$, where $\vvec = \w$ and $\nabla\vvec = 0$). Then $\psi - t \in H_0^1(V) \cap H^2(V)$ and $|\Delta\psi| = |\omega|$. By the Faber--Krahn inequality, the first Dirichlet eigenvalue of $V$ satisfies
\[
  \lambda_1(V) \ge \frac{\pi j_{0,1}^2}{|V|} > \frac{16}{|V|},
\]
where $j_{0,1} \approx 2.4048$ is the first positive zero of the Bessel function $J_0$. Integrating $|\nabla(\psi-t)|^2$ by parts and applying Poincaré's inequality yields
\[
  \|\vvec\|_{L^2(V)}^2
  = -\int_V (\psi - t)\Delta\psi\,dz
  \le \lambda_1(V)^{-1/2} \|\vvec\|_{L^2(V)} \|\omega\|_{L^2(V)},
\]
whence $\|\vvec\|_{L^2(V)} \le \frac{1}{4}|V|^{1/2}\|\omega\|_{L^2(V)}$.

If $c \le AE$, then~\eqref{eq:closed-bound} holds immediately. Otherwise, set $b := \sqrt{2(c - AE)} > 0$. After discarding a further null set of $t$ (so that the Sobolev trace of $|\vvec|$ on $\Gamma$ coincides $\mathcal{H}^1$-a.e.\ with its quasicontinuous representative), we have $|\vvec|^2 = 2(c - q) \ge 2(c - AE) = b^2$ on $\Gamma$. Thus $(b - |\vvec|)_+ \in H_0^1(V)$, and Poincaré's inequality gives
\[
  \|(b - |\vvec|)_+\|_{L^2(V)}
  \le \lambda_1(V)^{-1/2} \|\nabla(b - |\vvec|)_+\|_{L^2(V)}
  \le \frac{1}{4}|V|^{1/2} \|\nabla\vvec\|_{L^2(V)}.
\]
Since $b \le (b - |\vvec|)_+ + |\vvec|$ pointwise in $V$, $|\omega| \le \sqrt{2}\,|\nabla\vvec|$, and $\int_V |\nabla\vvec|^2\,dz \le E$, the triangle inequality in $L^2(V)$ yields
\[
  b\,|V|^{1/2} \le \frac{1 + \sqrt{2}}{4}|V|^{1/2}\sqrt{E}.
\]
Hence $b \le \frac{1+\sqrt{2}}{4}\sqrt{E} < 0.61\sqrt{E}$ and $c = AE + \frac{1}{2}b^2 \le AE + \frac{3+2\sqrt{2}}{32}E < AE + 0.19E < (A+1)E$.
\end{proof}

\begin{proof}[Proof of~\eqref{eq:speed-bound} in Theorem~\ref{thm:main-Euler}]
Set $I := \bigl[\frac{1}{2}a^2 - AE,\, \frac{1}{2}a^2 + AE\bigr]$ and $N := (A + 1)E$.

\emph{Gap principle.} Let $J \subset \R$ be an open interval such that for a.e.\ $t \in \R$, the constant value of $\Phi$ on every component of $\{\psi = t\}\cap\Om$ lies outside $J$. Choose a Lipschitz nondecreasing function $\beta \colon \R \to [0,1]$ such that $\beta \equiv 0$ to the left of $J$ and $\beta \equiv 1$ to the right of $J$. Then $\beta(\Phi) \in W^{1,p}_{\mathrm{loc}}(\Om)$, and we claim that $\nabla(\beta(\Phi)) = \mathbf{0}$ a.e.\ in $\Om$. Indeed, on $Y := \{z \in \Om : \nabla\Phi(z) \neq \mathbf{0},\; \Phi(z) \in J\}$, equation~\eqref{eq:Bernoulli} implies $|\nabla\psi| = |\vvec| > 0$. By the coarea formula,
\[
  \int_Y |\nabla\psi|\,dz = \int_\R \mathcal{H}^1(Y \cap \{\psi = t\})\,dt = 0,
\]
so $|Y| = 0$ and $\nabla(\beta(\Phi)) = \beta'(\Phi)\nabla\Phi = \mathbf{0}$ a.e.\ in $\Om$. Since $\Om$ is connected, $\beta(\Phi)$ is constant a.e.\ in $\Om$.

\emph{Disk case ($\Om = B$).} By Lemma~\ref{lem:level-lines} and Lemma~\ref{lem:closed-lines}, every regular component of $\{\psi=t\}\cap B$ is either closed (with value $\le N$) or reaches $S_1$ (with value in $I$). The constant $\beta(\Phi)$ must equal its boundary trace $\beta(\frac{1}{2}a^2 + q)$ on $S_1$. Set $M := \max\{N, \frac{1}{2}a^2 + AE\}$. Applying the gap principle to any open interval $J \subset (M, \infty)$ gives $\beta(\Phi) \equiv 0$, hence $\Phi \le M$ a.e.\ in $B$. If $\frac{1}{2}a^2 - AE > N$, applying the gap principle to $J = (N, \frac{1}{2}a^2 - AE)$ gives $\beta(\Phi) \equiv 1$, hence $\Phi \ge \frac{1}{2}a^2 - AE$ a.e.\ in $B$. Otherwise $\frac{1}{2}a^2 \le (2A+1)E$ (i.e.\ $a^2 \le (4A+2)E$), in which case $\Phi = q + \frac{1}{2}|\vvec|^2 \ge q \ge -AE$ gives $\frac{1}{2}a^2 - \Phi \le (3A+1)E$. In all cases,
\begin{equation}\label{eq:Phi-bound}
  \Bigl|\Phi - \frac{1}{2}a^2\Bigr| \le (3A + 1)E \qquad \text{a.e.\ in } \Om.
\end{equation}

\emph{Exterior case ($\Om = \R^2\setminus\overline{B}$).} Since $\int_1^\infty \int_{S_r} |\nabla\vvec|^2\,ds\,dr = E < \infty$ and $\int_2^\infty (r\ln r)^{-1}\,dr = \infty$, there exists a sequence $R_j \to \infty$ such that
\[
  R_j \ln R_j \int_{S_{R_j}} |\nabla\vvec|^2\,ds \to 0.
\]
By Cauchy--Schwarz on $S_{R_j}$, $\osc_{S_{R_j}} \vvec \le \bigl(2\pi R_j \int_{S_{R_j}} |\nabla\vvec|^2\,ds\bigr)^{1/2} = o\bigl((\ln R_j)^{-1/2}\bigr)$, whereas $|\mean{\vvec}(R_j)| \le a + \sqrt{E\ln R_j} = O(\sqrt{\ln R_j})$. Hence $\osc_{S_{R_j}} |\vvec|^2 \to 0$. Combined with Lemma~\ref{lem:pressure}, after passing to a subsequence we obtain $\Phi \to \Phi_\infty \in (-\infty, +\infty]$ uniformly on $S_{R_j}$.

Any regular component $\Gamma$ of $\{\psi = t\}\cap\Om$ that is neither closed nor reaches $S_1$ is unbounded, hence meets $S_{R_j}$ for all sufficiently large $j$; after discarding the null set of $t$ arising from exceptional points on the countably many circles $S_{R_j}$, the constant value of $\Phi$ on $\Gamma$ must equal $\Phi_\infty$. Thus all regular level-line values lie in $I \cup (-\infty, N] \cup \{\Phi_\infty\}$, and for any gap $J$ the constant $\beta(\Phi)$ must agree with both $\beta(\frac{1}{2}a^2 + q)$ on $S_1$ and $\lim_{j\to\infty}\beta(\Phi|_{S_{R_j}})$.

If $\Phi_\infty > M$, choosing a bounded open gap $J \subset (M, \Phi_\infty)$ gives $\beta = 0$ on $S_1$ and $\beta = 1$ on $S_{R_j}$ for large $j$, a contradiction. If $\frac{1}{2}a^2 - AE > N$ and $\Phi_\infty < \frac{1}{2}a^2 - AE$, choosing $J = (c, \frac{1}{2}a^2 - AE)$ with $\max\{N, \Phi_\infty\} < c < \frac{1}{2}a^2 - AE$ gives $\beta = 1$ on $S_1$ and $\beta = 0$ on $S_{R_j}$ for large $j$, again impossible. Consequently, either $\Phi_\infty \in I$, or $a^2 \le (4A+2)E$ and $\Phi_\infty \le M$. The disk argument then yields~\eqref{eq:Phi-bound} verbatim.

Finally, $|\vvec|^2 - a^2 = 2\bigl(\Phi - \frac{1}{2}a^2\bigr) - 2q$ together with~\eqref{eq:pressure-bound} and~\eqref{eq:Phi-bound} gives~\eqref{eq:speed-bound} with $C_1 = 8A + 2$.
\end{proof}

\section{Small-Energy Rigidity}

\begin{proof}[Proof of rigidity in Theorem~\ref{thm:main-Euler}]
Set $\varepsilon := (2C_1)^{-1} = (16A+4)^{-1}$, and assume $a = |\w| > 0$ and $E \le \varepsilon a^2$. Rotating coordinates so that $\w = (a,0)$ and extending $\vvec$ by $\w$ across $S_1$, inequality~\eqref{eq:speed-bound} yields
\begin{equation}\label{eq:speed-pinch}
  \frac{a^2}{2} \le |\vvec|^2 \le \frac{3a^2}{2} \qquad \text{a.e.\ in } \R^2.
\end{equation}
In particular, $\vvec/|\vvec| \in H^1_{\mathrm{loc}}(\R^2; S^1)$ with $|\nabla(\vvec/|\vvec|)| \le 2|\vvec|^{-1}|\nabla\vvec| \in L^2(\R^2)$. By the Sobolev lifting theorem of Bethuel--Zheng~\cite{BZ88}, there exists $\alpha \in H^1_{\mathrm{loc}}(\R^2)$ such that $\vvec/|\vvec| = (\cos\alpha, \sin\alpha)$, with $|\nabla\alpha| = |\nabla(\vvec/|\vvec|)| \in L^2(\R^2)$. Since $\vvec = (a,0)$ on $\R^2\setminus\Om$, subtracting an integer multiple of $2\pi$ ensures $\alpha = 0$ on $\R^2\setminus\Om$ (and hence $\alpha|_{S_1} = 0$).

Define the angle current
\[
  J := v_1\nabla v_2 - v_2\nabla v_1 = |\vvec|^2 \nabla\alpha \in L^2(\Om;\R^2).
\]
We claim that $J$ is divergence-free in $\Om$. Since $\dv\vvec = 0$ and $\omega = \partial_y v_1 - \partial_x v_2$, we have $\Delta v_1 = \partial_y\omega$ and $\Delta v_2 = -\partial_x\omega$ in $\mathcal{D}'(\Om)$. For any $\varphi \in C_c^\infty(\Om)$, the products $v_i\varphi$ belong to $H_0^1(\Om)$ (as $\vvec \in H^1_{\mathrm{loc}}\cap L^\infty$). Expanding $\nabla(v_i\varphi)$ and integrating by parts against smooth approximations of $v_i\varphi$ in $H_0^1(\Om)$ gives
\begin{align*}
  \int_\Om J\cdot\nabla\varphi\,dz
  &= \int_\Om \bigl[\nabla v_2 \cdot \nabla(v_1\varphi) - \nabla v_1 \cdot \nabla(v_2\varphi)\bigr]\,dz\\
  &= -\int_\Om \omega\bigl[\partial_x(v_1\varphi) + \partial_y(v_2\varphi)\bigr]\,dz
  = -\int_\Om \omega\,\vvec\cdot\nabla\varphi\,dz.
\end{align*}
By~\eqref{eq:Bernoulli} and~\eqref{eq:speed-pinch}, $\nabla\Phi = \omega\,\vvec^\perp \in L^2(\Om)$, so $\Phi \in H^1_{\mathrm{loc}}(\Om)$. Since $\vvec^\perp \cdot \nabla^\perp\varphi = (-v_2)(-\partial_y\varphi) + v_1(\partial_x\varphi) = \vvec\cdot\nabla\varphi$, we obtain
\[
  \int_\Om J\cdot\nabla\varphi\,dz = -\int_\Om \nabla\Phi \cdot \nabla^\perp\varphi\,dz = 0.
\]
Because $J \in L^2(\Om)$, by density $\int_\Om J\cdot\nabla\varphi\,dz = 0$ for every compactly supported $\varphi \in H_0^1(\Om)$.

\emph{Disk case ($\Om = B$).} Taking $\varphi = \alpha \in H_0^1(B)$ immediately gives $\int_B |\vvec|^2 |\nabla\alpha|^2\,dz = 0$.

\emph{Exterior case ($\Om = \R^2\setminus\overline{B}$).} For $R > 1$, define the logarithmic cutoff $\eta_R(z) := 1$ for $|z|\le R$, $\eta_R(z) := \ln(R^2/|z|)/\ln R$ for $R < |z| < R^2$, and $\eta_R(z) := 0$ for $|z|\ge R^2$. Taking $\varphi = \alpha\eta_R^2 \in H_0^1(\Om)$ yields
\begin{align*}
  \int_\Om |\vvec|^2 |\nabla\alpha|^2 \eta_R^2\,dz
  &= -2 \int_{R<|z|<R^2} |\vvec|^2 \alpha\eta_R\,\nabla\alpha\cdot\nabla\eta_R\,dz\\
  &\le 2 \left(\int_{R<|z|<R^2} |\vvec|^2|\nabla\alpha|^2\,dz\right)^{1/2}
         \left(\int_{R<|z|<R^2} |\vvec|^2 \alpha^2 |\nabla\eta_R|^2\,dz\right)^{1/2}.
\end{align*}
Since $\alpha|_{S_1} = 0$, the same radial Cauchy--Schwarz bound as in Lemma~\ref{lem:pressure} gives $\int_0^{2\pi} \alpha(r,\theta)^2\,d\theta \le \|\nabla\alpha\|_{L^2(\Om)}^2 \ln r$. Using $|\nabla\eta_R| = (r\ln R)^{-1}$ on $R < r < R^2$ and~\eqref{eq:speed-pinch},
\[
  \int_{R<|z|<R^2} |\vvec|^2 \alpha^2 |\nabla\eta_R|^2\,dz
  \le \frac{3a^2}{2}\|\nabla\alpha\|_{L^2(\Om)}^2 \frac{1}{(\ln R)^2} \int_R^{R^2} \frac{\ln r}{r}\,dr
  = \frac{9a^2}{4}\|\nabla\alpha\|_{L^2(\Om)}^2,
\]
which stays bounded uniformly in $R$. Since $\int_{R<|z|<R^2} |\vvec|^2|\nabla\alpha|^2\,dz \to 0$ as $R\to\infty$, letting $R\to\infty$ gives $\int_\Om |\vvec|^2|\nabla\alpha|^2\,dz = 0$ in both cases.

By~\eqref{eq:speed-pinch} and $\alpha|_{S_1} = 0$, it follows that $\alpha \equiv 0$, so $\vvec = (\rho, 0)$ with $\rho = |\vvec| > 0$. The divergence-free condition $\partial_x\rho = 0$ implies that $\rho$ is independent of $x$ on every connected horizontal segment of $\Om$. For $|y| < 1$, every horizontal segment in $\Om$ (the chord in $B$, or the two rays in $\R^2\setminus\overline{B}$) meets $S_1$, where $\rho = a$; hence $\rho = a$ a.e.\ on $\Om \cap \{|y| < 1\}$. In the exterior case, on $\{|y| > 1\}$ each horizontal line has infinite length, so $\int_{\Om\cap\{|y|>1\}} |\rho'(y)|^2\,dx\,dy \le E < \infty$ forces $\rho'(y) = 0$ a.e.\ on $\{|y|>1\}$. Since $\rho \in H^1_{\mathrm{loc}}(\Om)$ has no jump across $|y| = 1$ (for $|x|>1$), we conclude that $\rho \equiv a$, i.e.\ $\vvec \equiv \w$.
\end{proof}

\section{Proof of Theorem~\ref{thm:main-NS}}

To link the Dirichlet integral and the vorticity energy on the middle annulus, we record the following elementary boundary defect bound.

\begin{lemma}\label{lem:defect}
Let $\w$ be a smooth solenoidal field in a neighborhood of $\overline{\Om}_{\rho,\sigma}$ ($0 < \rho < \sigma$). Then
\begin{equation}\label{eq:defect}
  \left|\int_{\Om_{\rho,\sigma}} \bigl(|\nabla\w|^2 - \omega^2\bigr)\,dz\right|
  \le \sum_{r \in \{\rho,\sigma\}} r \int_{S_r} |\partial_\tau\w|^2\,ds
  \le \sum_{r \in \{\rho,\sigma\}} r \int_{S_r} |\nabla\w|^2\,ds.
\end{equation}
\end{lemma}

\begin{proof}
Since $\partial_x w_1 + \partial_y w_2 = 0$, a direct expansion gives
\[
  |\nabla\w|^2 - \omega^2
  = (\partial_x w_1)^2 + (\partial_y w_2)^2 + 2\partial_y w_1\,\partial_x w_2
  = -2\det\nabla\w.
\]
For any constant $c \in \R$, $\det\nabla\w = \dv\bigl((w_1 - c)(\partial_y w_2, -\partial_x w_2)\bigr)$. On $S_r$, the dot product of $(\partial_y w_2, -\partial_x w_2)$ with the outward unit normal $e_r = (\cos\theta,\sin\theta)$ equals $\partial_\tau w_2$. Applying the divergence theorem on $\Om_{\rho,\sigma}$ (choosing $c = \mean{w}_1(\sigma)$ and $c = \mean{w}_1(\rho)$ separately via $\int_{S_r}\partial_\tau w_2\,ds = 0$) yields
\[
  \int_{\Om_{\rho,\sigma}} \det\nabla\w\,dz
  = \int_{S_\sigma} \bigl(w_1 - \mean{w}_1(\sigma)\bigr)\,\partial_\tau w_2\,ds
  - \int_{S_\rho} \bigl(w_1 - \mean{w}_1(\rho)\bigr)\,\partial_\tau w_2\,ds.
\]
By Cauchy--Schwarz and Wirtinger's inequality on $S_r$,
\[
  \left|\int_{S_r} \bigl(w_1 - \mean{w}_1(r)\bigr)\,\partial_\tau w_2\,ds\right|
  \le r \|\partial_\tau w_1\|_{L^2(S_r)} \|\partial_\tau w_2\|_{L^2(S_r)}
  \le \frac{r}{2} \int_{S_r} |\partial_\tau\w|^2\,ds.
\]
Multiplying by $2$ gives~\eqref{eq:defect}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main-NS}]
Let $\eta > 0$ be a small universal constant to be fixed below. If $E \ge \eta m^2$, then
\[
  |\w_0 - \w_\infty| \le 2m \le \frac{2}{\eta}\frac{E}{m}.
\]
Assume therefore that $E < \eta m^2$.

\emph{Step~1: Boundary layers.} Define the rescaled fields $\uvec_k(Z) := \w_k(r_{1k} Z)$ on $\{1 < |Z| < r_{2k}/r_{1k}\}$ and $\vvec_k(Z) := \w_k(r_{2k} Z)$ on $\{r_{1k}/r_{2k} < |Z| < 1\}$. Passing to a subsequence, $\uvec_k \rightharpoonup \uvec$ in $H^1_{\mathrm{loc}}(\{|Z|\ge 1\})$ and $\vvec_k \rightharpoonup \vvec$ in $H^1_{\mathrm{loc}}(\overline{B}\setminus\{0\})$, with traces $\uvec|_{S_1} = \w_0$ and $\vvec|_{S_1} = \w_\infty$. Since the rescaled viscosities are $r_{ik}^{-1} \to 0$, $\uvec$ and $\vvec$ solve the steady Euler equations in $\R^2\setminus\overline{B}$ and $B\setminus\{0\}$, respectively, with $D(\uvec), D(\vvec) \le D_* < \infty$.

Because a point has zero $H^1$-capacity in $\R^2$, we have $\vvec \in H^1(B)$. Moreover, the singularity of $\vvec$ at $0$ is removable for~\eqref{eq:Euler}: for any $\eta_{\mathrm{t}} \in C_c^\infty(B)$, test with the solenoidal field $\nabla^\perp\bigl(\chi_\delta(\eta_{\mathrm{t}} - \eta_{\mathrm{t}}(0))\bigr)$, where $\chi_\delta \in C^\infty(\R^2)$ vanishes on $B_\delta$, equals $1$ outside $B_{2\delta}$, and satisfies $|D^j \chi_\delta| \le C\delta^{-j}$ ($j=1,2$). On $B_{2\delta}$, the product rule gives $\bigl|D^2\bigl(\chi_\delta(\eta_{\mathrm{t}} - \eta_{\mathrm{t}}(0))\bigr)\bigr| \le C\delta^{-1}$, so its $L^2(B_{2\delta})$ norm is bounded uniformly in $\delta$. Since $\vvec \in H^1(B) \hookrightarrow L^4(B)$ implies $\vvec\otimes\vvec \in L^2(B)$, we have $\|\vvec\otimes\vvec\|_{L^2(B_{2\delta})} \to 0$ as $\delta\to 0$, and hence $\int_B (\vvec\otimes\vvec):\nabla(\nabla^\perp\eta_{\mathrm{t}})\,dz = 0$.

\emph{Step~2: Energies of the boundary layers.} By weak lower semicontinuity, $D_\omega(\uvec) \le E$ and $D_\omega(\vvec) \le E$. Extending $\uvec - \w_0$ and $\vvec - \w_\infty$ by $\mathbf{0}$ across $S_1$ produces divergence-free fields $\hvec \in \dot{H}^1(\R^2;\R^2)$. By Plancherel's identity (since $\xi\cdot\widehat{\hvec}(\xi) = 0$ gives $|\xi|^2|\widehat{\hvec}|^2 = |\widehat{\omega(\hvec)}|^2$), $\|\nabla\hvec\|_{L^2(\R^2)} = \|\omega(\hvec)\|_{L^2(\R^2)}$, and hence
\[
  D(\uvec) = D_\omega(\uvec) \le E, \qquad D(\vvec) = D_\omega(\vvec) \le E.
\]

\emph{Step~3: Middle region.} Because $\uvec_k \rightharpoonup \uvec$ in $H^1_{\mathrm{loc}}(\{|Z|\ge 1\})$ and $\vvec_k \rightharpoonup \vvec$ in $H^1_{\mathrm{loc}}(\overline{B}\setminus\{0\})$, the radial circle means $\mean{\uvec}_k$ and $\mean{\vvec}_k$ are bounded in $H^1$ on compact radial intervals, hence converge uniformly there. Choose $R_k \to \infty$ slowly enough that $R_k^8 < r_{2k}/r_{1k}$, $\mean{\uvec}_k - \mean{\uvec} \to 0$ uniformly on $[1, R_k^2]$, and $\mean{\vvec}_k - \mean{\vvec} \to 0$ uniformly on $[R_k^{-2}, 1]$. By the mean value theorem for $\int_{R_k}^{R_k^2} \sigma^{-1}\,d\sigma = \ln R_k$, there exist $\sigma_{1k}, \sigma_{2k} \in [R_k, R_k^2]$ such that, setting $\rho_{1k} := \sigma_{1k} r_{1k}$ and $\rho_{2k} := r_{2k}/\sigma_{2k}$,
\[
  \rho_{ik} \int_{S_{\rho_{ik}}} |\nabla\w_k|^2\,ds \le \frac{D(\w_k)}{\ln R_k} \to 0 \qquad (i = 1, 2).
\]
Then $\rho_{1k} \to \infty$ and $\rho_{2k}/\rho_{1k} \ge r_{2k}/(R_k^4 r_{1k}) > R_k^4 \to \infty$, while Cauchy--Schwarz on $S_{\rho_{ik}}$ gives
\[
  \max_{S_{\rho_{ik}}} |\w_k - \mean{\w}_k(\rho_{ik})|
  \le \left(2\pi \rho_{ik}\int_{S_{\rho_{ik}}} |\nabla\w_k|^2\,ds\right)^{1/2} \to 0 \qquad (i = 1, 2).
\]
By Lemma~\ref{lem:defect}, the Dirichlet energies on the middle annuli satisfy
\[
  \limsup_{k\to\infty} D(\w_k; \Om_{\rho_{1k},\rho_{2k}})
  \le \limsup_{k\to\infty} D_\omega(\w_k; \Om_{\rho_{1k},\rho_{2k}})
  \le E.
\]

For every $r \ge 1$, the Pythagorean identity on $S_r$ gives $|\mean{\uvec}(r)|^2 = \mean{|\uvec|^2}(r) - \mean{|\uvec - \mean{\uvec}(r)|^2}(r)$. Since $\uvec \in H^1_{\mathrm{loc}}$ implies $|\uvec|^2 \in W^{1,1}_{\mathrm{loc}}$, the circle mean $r \mapsto \mean{|\uvec|^2}(r)$ is continuous, so~\eqref{eq:speed-bound} yields $\bigl|\mean{|\uvec|^2}(r) - |\w_0|^2\bigr| \le C_1 E$ for every $r \ge 1$. Together with the scale-invariant trace inequality $\mean{|\uvec - \mean{\uvec}(r)|^2}(r) \le C_2 \int_{A_{r,2r}} |\nabla\uvec|^2\,dz \le C_2 E$ on the adjacent dyadic annulus $A_{r,2r}$, we obtain
\begin{equation}\label{eq:mean-energy}
  \bigl|\,|\mean{\uvec}(r)|^2 - |\w_0|^2\,\bigr| \le (C_1 + C_2)E \qquad (r \ge 1),
\end{equation}
with $C_2 > 0$ universal, and analogously $\bigl||\mean{\vvec}(r)|^2 - |\w_\infty|^2\bigr| \le (C_1 + C_2)E$ for all $r \in (0,1]$. In particular, the sequences $\mean{\uvec}(\sigma_{1k})$ and $\mean{\vvec}(1/\sigma_{2k})$ are bounded, so after passing to a further subsequence, $\w_k \to \w'_0$ uniformly on $S_{\rho_{1k}}$ and $\w_k \to \w'_\infty$ uniformly on $S_{\rho_{2k}}$, where $\w'_0 := \lim_{k\to\infty}\mean{\uvec}(\sigma_{1k})$ and $\w'_\infty := \lim_{k\to\infty}\mean{\vvec}(1/\sigma_{2k})$.

\emph{Step~4: Conclusion.} Choose the universal threshold
\[
  \eta := \min\left\{\frac{\varepsilon}{8},\; \frac{1}{2C_0},\; \frac{1}{8(C_1 + C_2)}\right\},
\]
where $C_0$ is the universal constant in the second basic estimate~\cite{GKR23} and $\varepsilon, C_1$ are from Theorem~\ref{thm:main-Euler}. Suppose first that $|\w_\infty| = m$. Since $D(\vvec) \le E < \eta m^2 \le \varepsilon |\w_\infty|^2$, Theorem~\ref{thm:main-Euler} applied to $\vvec$ on $B$ gives $\vvec \equiv \w_\infty$, and therefore $\w'_\infty = \w_\infty$.

In particular, $\max\{|\w'_0|, |\w'_\infty|\} \ge |\w'_\infty| = m > 0$, so the second basic estimate~\cite{GKR23} applies to $\w_k$ on the expanding annuli $\Om_{\rho_{1k},\rho_{2k}}$ and gives
\begin{equation}\label{eq:middle-sbe}
  |\w'_0 - \w'_\infty| \le \frac{C_0 E}{\max\{|\w'_0|, |\w'_\infty|\}}.
\end{equation}
Since $\w'_\infty = \w_\infty$ and $\eta \le (2C_0)^{-1}$, \eqref{eq:middle-sbe} implies $|\w'_0 - \w_\infty| \le C_0 E/m < C_0\eta m \le m/2$, whence $|\w'_0| \ge m/2$. Passing to the limit $r = \sigma_{1k}$ in~\eqref{eq:mean-energy} then gives
\[
  |\w_0|^2 \ge |\w'_0|^2 - (C_1 + C_2)E > \frac{m^2}{4} - (C_1 + C_2)\eta m^2 \ge \frac{m^2}{8}.
\]
Consequently, $D(\uvec) \le E < \eta m^2 \le \frac{\varepsilon}{8} m^2 < \varepsilon |\w_0|^2$. Applying Theorem~\ref{thm:main-Euler} to $\uvec$ on $\R^2\setminus\overline{B}$ yields $\uvec \equiv \w_0$, so $\w'_0 = \w_0$. Substituting $\w'_0 = \w_0$ and $\w'_\infty = \w_\infty$ into~\eqref{eq:middle-sbe} yields $|\w_0 - \w_\infty| \le C_0 E/m$.

The case $|\w_0| = m$ is completely symmetric, starting with $\uvec$ on $\R^2\setminus\overline{B}$ to obtain $\w'_0 = \w_0$, then deducing $|\w_\infty|^2 \ge m^2/8$ and $\vvec \equiv \w_\infty$. Combining the two regimes $E < \eta m^2$ and $E \ge \eta m^2$ establishes~\eqref{eq:main-NS} with $C = \max\{C_0, 2/\eta\}$.
\end{proof}

\section*{AI Disclosure}

A large language model (Claude) was used substantially in finding and drafting the arguments of this paper. The author is responsible for verifying all statements.


\end{document}